\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\vol}{vol}

\begin{document}
\title[Induced Freiman subsets]{Small Induced Sets Preserving the Integral Freiman Group}
\date{Preprint, December 2026}

\begin{abstract}
Let \(A\) be a nonempty set of \(n\) elements in an abelian group,
with \(|A+A|=Kn\). We find a subset \(B\subseteq A\) of size
\(O(K\log^2(2n)\log(2+\log(2n)))\) such that every Freiman
homomorphism from \(B\) to any abelian group extends uniquely to
\(A\). Only pair-sum equalities internal to \(B\) are required.
Thus inclusion preserves the integral Freiman group, including
its torsion. Each omitted point has an affine integral expression
of length \(O(\log(2n))\) in the selected points.
For each fixed integer \(h\ge1\), the sharp worst-case support
size for matching all moments through degree \(h\) of rational
Freiman coordinates is \(\Theta_h(K\log^{h-1}(2K))\).
In degree two the lower bound holds even for covariance alone.
A single rational probability measure on
\(O(K\log(2n)/\epsilon^2)\) points of \(A\) matches the first two
moments exactly and approximates every Freiman character average
to within \(\epsilon\).
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}
\section{What an induced pair table can determine}

Write \(n=|A|>0\), \(K=|A+A|/n\), \(u=\log(2n)\), \(R=\log(2+u)\). All groups are abelian. A Freiman map preserves every equality of two pair sums, with repetitions allowed. We ask how many of the original vertices suffice to specify all such maps. In the induced table on \(B\subseteq A\) the only comparisons available are those whose four entries are in \(B\). In particular one may not impose extra equations obtained by eliminating missing vertices.

Conlon and Gowers \cite[Theorem 1.2]{CG} consider extension
from a random subset of an entire finite abelian group to the group,
also for arbitrary abelian targets. Here we select vertices from an arbitrary fixed set and ask for extension back to that set, simultaneously for all targets. Universal groups make it important to generate relations over the integers. In a separate question, matching finitely many polynomial moments by positive weights is the setting of Tchakaloff's theorem \cite{BT}. We bound the dimension of the restricted polynomial space using doubling and give sets on which that bound is attained in order of magnitude.

\begin{theorem}\label{extension}
For any \(o\in A\) there is a subset \(B\subseteq A\) containing
\(o\), of size at most \(C K u^2R\), such that
\[
           \operatorname{Freim}(A,G)\ \xrightarrow{\ \sim\ }\
           \operatorname{Freim}(B,G)
\]
by restriction for every abelian group \(G\). There is a common
set \(B_*\subseteq B\) of size \(O(Ku)\) such that each \(x\in A\)
has integer coefficients \(c_{x,b}\) satisfying
\[
 \sum_{b\in B_*}c_{x,b}=1,\qquad
 \sum_{b\in B_*}|c_{x,b}|\le C u,\qquad
 f(x)=\sum_{b\in B_*}c_{x,b}f(b)
\]
for every Freiman map \(f:A\to G\).
\end{theorem}

Li \cite[Sections 3--5]{Li} already obtains short generating
words, compresses an integral relation list by an index argument
and uses the resulting presentations to count hosts. With a
complete difference graph his parameter is controlled by
\(|A-A|/n\). A presentation on selected generators may still
encode relations through eliminated vertices. We sample sums
to obtain a bound linear in \(|A+A|/n\), and retain the paths
that witness the defining comparisons inside the selected set.

The universal ambient group construction goes back to Lev and Konyagin, as described in \cite[Section 5.5, Theorem 5.39]{TV}. We use its anchored version. The anchored integral group is the free abelian group on the points with \(o\) set to zero, modulo the subgroup generated by all pair comparisons. Theorem~\ref{extension} asserts that inclusion induces an isomorphism of these groups, including the torsion. The bound counts the selected vertices. A dictionary listing the expressions for every \(x\) is additional data.

\begin{theorem}\label{mom}
For each fixed integer \(h\ge1\) the uniform probability on \(A\) can be replaced by a rational probability on \(O_h(K\log^{h-1}(2K))\) of its vertices with the same expectations of every polynomial of degree at most \(h\) in every finite list of rational-valued Freiman coordinates. This order is attained along a sequence with \(K\to\infty\). For \(h=2\) it is necessary even for matching covariance alone.
\end{theorem}

\begin{theorem}\label{cap}
Let \(0<\epsilon\le1/2\). There is a rational probability measure
\(\nu\) on at most \(C Ku/\epsilon^2\) points of \(A\) such that
\(\E_\nu P=\E_A P\) for every polynomial \(P\) of degree at most
two in rational Freiman coordinates, and
\[
  \sup_{f:A\to\T\ {\rm Freiman}}
  |\E_\nu e(f)-\E_A e(f)|\le\epsilon,\qquad e(t)=\exp(2\pi i t).
\]
Here \(\E_A\) denotes uniform averaging on \(A\). The support of
\(\nu\) lies in a set \(B\) with the extension property of
Theorem~\ref{extension} and \(|B|\ll\min\{n,Ku^2(R+\epsilon^{-2})\}\).
Allowing \(|B|\ll\min\{n,Ku^2(R+\epsilon^{-2})/\epsilon\}\), we
can also require the uniform law on \(B\) to satisfy the same
character estimate.
\end{theorem}

The distinction between the support of \(\nu\) and the larger
set \(B\) matters. The extra vertices witness the relations needed
for extension. They can have zero weight in the moment equations.

\section{An integral presentation by reflected sums}
\begin{proof}[Proof of Theorem~\ref{extension}]
For \(s\in2A\) the row is the partial involution \(x\mapsto s-x\) whenever both endpoints lie in \(A\). We construct a rooted tree on \(A\) of depth \(r=O(u)\) using \(m=O(Ku)\) distinct row labels.

Start from \(U=\{o\}\). In a round draw \(k=\lceil K\rceil\) labels independently with replacement from the uniform distribution on the \emph{distinct sums} \(2A\). Enlarge \(U\) by all valid images of its \emph{old} vertices under these rows. For each \(y\in A\setminus U\), exactly \(|U|\) labels send an old vertex to \(y\). With \(a=|U|/n\), its probability of remaining unreached is
\[
             (1-|U|/(Kn))^k\le e^{-a}.
\]
Thus some choice adds at least \((n-|U|)(1-e^{-a})\) vertices. While \(a\le1/2\) this increases \(|U|\) by at least \(|U|/4\). Subsequently each round shrinks the unreached population by a factor at most \(e^{-1/2}\). An integer population below one vanishes. The choices can be made deterministically by conditional expectation. Attach each new vertex to one old parent that reaches it. The resulting tree has the asserted parameters. Take \(r\ge1\) to be an integer upper bound for its depth with \(r\asymp u\).

Introduce a formal letter \(v_s\) for each row used, and assign words \(w_x\in\mathbb Z^m\) recursively by
\begin{equation}
             w_o=0,\qquad w_y=v_s-w_x
                 \quad\text{for a tree edge }x+y=s. \tag{1}
\end{equation}
Their \(\ell^1\) norms are at most \(r\). For each used label
choose one tree edge \(a_s+b_s=s\). For any Freiman map \(f\),
apply (1) to \(f-f(o)\) and then restore \(f(o)\). This gives
\[
 f(x)=\left(1-2\sum_s(w_x)_s\right)f(o)
       +\sum_s(w_x)_s\big(f(a_s)+f(b_s)\big).
\]
The sum of the entries of \(w_x\) alternates between zero and one
along each path. The displayed coefficients therefore sum to one
and have absolute sum at most \(2r+1\), even before collecting
repeated vertices. Take \(B_*=\{o\}\cup\bigcup_s\{a_s,b_s\}\).

Work first in \(\mathbb Z^m\) and list the rows
\begin{equation}
  w_a+w_b-w_c-w_d\quad (a+b=c+d\text{ in }A),\qquad
  v_s-w_{a_s}-w_{b_s}\quad(s\text{ used}). \tag{2}
\end{equation}
Each has Euclidean norm at most \(4r\). Their integral span \(L\) is generated by a sublist of size at most
\begin{equation}
             m(1+\log_2(4r)). \tag{3}
\end{equation}
Indeed choose a rational basis of \(q\) original rows and project to \(q\) columns with nonzero minor. This projection is injective on their rational span. The lattice generated by the basis has index in \(L\) at most the absolute minor, at most \((4r)^q\) by Hadamard. Add an original row outside the current lattice whenever possible. Each addition cuts the remaining index by an integer factor of at least two. The zero lattice needs no rows. This index argument is needed for torsion targets.

Mark the endpoints of every chosen representative edge \(a_s,b_s\), and the vertices of each retained relation in (2). Include \(o\) and \emph{all vertices on the tree paths from the marked sites to \(o\)}. This is \(B_0\), of size at most
\[
                1+r\big(2m+4m(1+\log_2(4r))\big).
\]
One may now add \emph{any} further vertices together with their paths. Write \(B\) for the resulting set. More generally it suffices to add sites in an order such that every new site \(y\) has an earlier \(x\) and an already certified pair \(a,b\) with \(x+y=a+b\). Each such site is forced by the preceding ones.

For a normalized Freiman map on \(B_0\), set \(v_s=f(a_s)+f(b_s)\). Every tree step on these paths is an actual relation \(x+y=a_s+b_s\) in \(B_0\). Consequently all its sites have their prescribed word values. Every selected comparison in (2) vanishes, and hence \emph{all} of \(L\) vanishes in the target by integer linear combination. Therefore \(x\mapsto w_x(v)\) extends the map to a Freiman map on \(A\). Any extension must obey (1), proving uniqueness. Additional paths or forced sites do not affect either direction. Translation handles the general case. Applying this with the universal anchored groups themselves gives the isomorphism.

\end{proof}
\subsection{Higher orders}
An order-\(j\) map preserves every equality of two \(j\)-term sums, with repetitions allowed. Its anchored group is defined by imposing those comparisons. The same construction can be required to give an isomorphism of anchored order-\(j\) groups \emph{for every \(2\le j\le H\) simultaneously}. For each \(j\) replace the first set of rows of (2) by
\[
             \sum_{i=1}^{j}(w_{a_i}-w_{b_i})
              \qquad\left(\sum_i a_i=\sum_i b_i\right).
\]
Keep the representative constraints from (2). The row norms are at most \(2jr\), so mark the at most \(2j\) operands of each of at most \(m(1+\log_2(2jr))\) selected comparisons. Take the union of all their paths for all \(j\). Every Freiman-\(j\) map on this set preserves pairs by padding, and hence is still forced by the paths. The selected \(j\)-relations give its unique extension of that order by the same argument. In particular at logarithmic depth the single induced subset has size at most
\[
                      C K H^2 u^2\log(2Hu+2).
\]

\section{Polynomial functions on a small sumset}
\begin{proof}[Proof of Theorem~\ref{mom}, upper bound]
Let \(A\) be finite nonempty in an abelian group, \(n=|A|\), \(K=|2A|/n\). Let \(B\subset\mathbb Z^d\) be the free labels of its anchored complete integral order-two Freiman group, with multiplicities \(w_b\). For any finite rational point set \(B\) let \(H_h(B)\) be the dimension over the rationals of all polynomial functions of total degree at most \(h\) restricted to \(B\), including constants.

We claim that \(H_h(B)\ll_h K\log^{h-1}(2K)\). The same bound holds for the image of any rational-vector-valued Freiman map on \(A\).

Indeed if \(B_s=\{b:w_b\ge s\}\), then
\[
            \sum_{s\ge1}|B_s+B|\le Kn,\qquad \sum_s|B_s|=n .
\]
At a projected sum with a first operand fibre of size at least \(s\), fixing the second operand gives at least \(s\) distinct physical sums by cancellation. Their projected sum depends only on the physical sum by the Freiman property. For each projected sum use this at the largest available \(s\), giving the layer inequality. Take a nonempty layer \(P=B_s\) with \(|P+B|\le K|P|\).

We prove the claim under just the hypotheses \(\varnothing\ne P\subseteq B,\ |P+B|\le K|P|\), independently of the dimension. The layer need not occupy all affine directions.
\smallskip\noindent\emph{Compressing exponents.} Use a degree-first monomial order compatible with addition, for example graded lexicographic order. For a finite point set \(U\), scan the monomials in order and keep each exponent whose evaluation column increases rank. Let \(D(U)\) be this set of exponents. It has \(|U|\) elements by interpolation, since products of affine functions separating a point from the others give delta functions. It is closed downward coordinatewise, since a dependence on earlier monomials remains such a dependence after multiplication by any monomial. If \(U\subset V\), then \(D(U)\subset D(V)\) by restriction of dependences. The number of exponents through degree \(h\) is exactly \(H_h(U)\).

For two sets the key inclusion is
\[
                      D(U)+D(V)\subseteq D(U+V).
\]
For \(\alpha\in D(U)\) take a functional on columns supported on \(U\) killing every earlier monomial and taking value one on \(x^\alpha\). Take the analogous functional at \(\beta\in D(V)\). Push the product functional to the sumset. By the binomial expansion it kills every exponent before \(\alpha+\beta\), since a surviving summand requires both indices to be at least their respective indices \emph{in the monomial order}. At \(\alpha+\beta\) only the pair \((\alpha,\beta)\) survives, with nonzero binomial coefficient in characteristic zero.

There is an equivalent interpretation of this inclusion via the initial exponents of Song and Zhang \cite[Lemmas 3.80--3.82]{SZ}. After common scaling, the two sets have integral coordinates. At the identity of the complex torus expand \(y^u\) in \(z_i=y_i-1\). Its coefficient at \(\alpha\) is \(\prod_i\binom{u_i}{\alpha_i}\), including for negative integer exponents by Taylor expansion. These polynomials form a triangular change from ordinary monomials with nonzero diagonal. The exponents of possible first nonzero terms of linear combinations are therefore exactly the evaluation pivots \(D(U)\). Multiplication of initial terms gives the same inclusion. The additional step needed for the moment estimate is the following degree-preserving compression.

Start with \(T=D(P)\subseteq U=D(B)\). Then \(|T+U|\le K|T|\). For \(i<j\) compress both sets simultaneously along the direction \(e_i-e_j\). With all other coordinates and the sum of those two coordinates fixed, replace the allowed \(j\)-coordinates by an initial interval of the same size starting at zero. This preserves inclusion, cardinality and each degree count. It cannot increase the sumset because in any output fibre the new sums are nested initial intervals, each of length the sum of the two input lengths minus one for nonempty inputs. The old output fibre had at least their maximum length by the integer sumset bound.

The new sets remain downsets. Decreasing an unrelated coordinate only enlarges the available fibre. For a two-coordinate fibre at total \(k\) with \(b>0\) sites, decreasing either coordinate in all possible ways gives at least \(\min(b,k)\) sites at total \(k-1\) when \(k\ge1\). Indeed the old \(j\)-indices form a subset of \([0,k]\). Take their union with their shifts by \(-1\), clipped to \([0,k-1]\). If the subset contains both endpoints but is not full, a gap contributes a new index to compensate for the clipped endpoint. This proves the assertion and supplies all the predecessors of the compressed interval.

Iterate until stationary. Every nontrivial change decreases the sum of the coordinate-index-weighted degrees over both sets. Thus we still have downsets \(T\subseteq U\) with \(|T+U|\le K|T|\) and the original degree counts, now with the additional rule
\begin{equation}
          x\in U,\quad x_j>0,\quad i<j
                \quad\Longrightarrow\quad x+e_i-e_j\in U. \tag{4}
\end{equation}
\smallskip\noindent\emph{Counting low degrees.} Write \(s(x)=|\operatorname{supp}x|\). The disjoint families
\(2x-1_J\), \(J\subseteq\operatorname{supp}x\), all lie in \(T+T\) for \(x\in T\), by downward closure. Coordinatewise ceiling after halving recovers \(x\). Hence
\[
        \sum_{x\in T}2^{s(x)}\le K|T|.
\]
Set \(l=\lceil\log_2(2K)\rceil\) and \(T'=\{x\in T:s(x)\le l\}\). Then \(|T'|\ge |T|/2\).

Fix \(k=h+1\) and choose an integer \(L\ge k\) satisfying
\[
           {L\choose k}>2K{l+k\choose k},\qquad
                   L=O_h((l+1)K^{1/k}).
\]
Such a choice follows from the elementary product formula. Every \(x\in U\) has at most \(k-1\) distinct occupied coordinates beyond \(L\). Otherwise downward closure and (4) put every squarefree monomial of degree \(k\) on the first \(L\) coordinates into \(U\). Adding these to \(T'\) gives at most \({l+k\choose k}\) representations per output, by choosing the added support among the occupied coordinates of the output. This contradicts \(|T+U|\le K|T|\).

The degree-at-most-\(h\) exponents supported on the first \(L\) coordinates number at most
\[
           {L+h\choose h}\ll_h K^{h/(h+1)}(l+1)^h
                            \ll_h K\log^{h-1}(2K),
\]
since \(\log(2K)\ll_h K^{1/(h+1)}\). If the ambient dimension is smaller the same upper bound applies.

For every other exponent \(v\in U\) of degree at most \(h\), add it to each \(x\in T'\). The output has at most \(l+h\) occupied coordinates, and at most \(2h\) occupied coordinates beyond \(L\), since \(x\in U\) and \(v\) has degree at most \(h\). To specify \(v\) from the output, mark one occupied coordinate of \(v\) beyond \(L\), then choose a monomial of degree at most \(h-1\) on the output support, with repetitions allowed. Thus the representation count is at most
\[
                      2h {l+2h-1\choose h-1}.
\]
Each pair determines \(x\) once \(v\) is known. Dividing the sumset bound by \(|T'|\) proves the claim. In degree two the last coordinate uses a bounded number of choices and the remaining unit uses \(O(\log(2K))\). This removes one logarithm from counting both units by support size alone.

Use the columns of the moment table through degree \(h\) including the constant. The uniform moment vector is a positive rational average of site evaluations in a space of dimension \(H_h(B)\). Rational dependence elimination with the constant coordinate retained leaves at most \(H_h(B)\) positive rational weights on original vertices. In degree two this costs \(O(K\log(2K))\), or the smaller of this and \((d+1)(d+2)/2\). 
Every rational-valued Freiman coordinate is affine in the universal free coordinates since homomorphisms to a rational vector space kill torsion. Hence the selected weights work simultaneously. In degree two we can attach all positive vertices by their paths in Section 2 without changing the order of the size bound, since \(K\le n\).
\end{proof}

\subsection{Sharpness}
Let \(l\to\infty\), \(b=2^l\), fix \(h\ge1\), and take a large integer \(M\), for example \(M=2^{3l}+2h\). Put
\[
 Q=[0,M-1]^l\cap\mathbb Z^l,\quad
 V=\{\alpha\in\mathbb N^l:|\alpha|_1\le h-1\}.
\]
Set
\[
 A=(Q\times\{0\})\ \cup\ (\{0\}\times\{e_0\})\
                \cup\ \bigcup_{j=1}^b (V\times\{e_j\}).
\]
Here \(e_0,\dots,e_b\) are the last \(b+1\) coordinate vectors. Work over the integers, or reduce modulo a prime \(p>10(M+h)\), which preserves all pair comparisons. The two groups of coordinates have sizes \(l\) and \(b+1\), respectively. We use \(\mathbb N\) including zero. The free coordinates are exactly the displayed coordinates, up to a change of integral basis. Indeed the origin is anchored, unit steps generate the labels throughout the grid, and each \((v,e_j)\) has label \((v,0)+(0,e_j)\) by a true pair equality with zero. These generators are independent by the integer-valued physical lift, valid also after reduction.

Writing \(n=M^l+1+b|V|\), we have
\[
       b M^l\le |2A|\le (2M)^l+(b+1)(M+h)^l+(1+b|V|)^2 .
\]
Thus \(K\asymp b\). Each thin layer \(j\ge1\) requires all \(|V|={l+h-1\choose h-1}\) weights. Indeed the binomial polynomials \(\prod_i {x_i\choose\alpha_i}\), \(\alpha\in V\), have triangular evaluation matrix with diagonal one on \(V\) in order of total degree. Consequently every site indicator on \(V\) is a polynomial there of degree at most \(h-1\). Multiply it by the layer coordinate \(y_j\), giving the individual vertex indicator on \(A\) in degree \(h\). Matching its positive mean forces that vertex into the support. Hence the lower bound \(b|V|\gg_h K\log^{h-1}(2K)\).
\subsection{Covariance alone}
Take \(h=2\), so \(V=\{0,e_1,\ldots,e_l\}\) in the grid coordinates. Use the finite prime model above. Let a probability on these sites have the same covariance in the displayed free coordinates as the uniform law. We show that it has positive mass at every thin vertex, without imposing its mean.

Let \(p_j\) be the mass on thin layer \(j\), including the singleton reference layer \(0\). For distinct \(j,k\), the covariance of their indicator coordinates is \(-p_jp_k\). All pair products are positive and fixed by the covariance. Three distinct indices recover each \(p_j\) by division and a positive square root. Next \(\operatorname{Cov}(x_i,y_0)=-p_0\mathbb E x_i\) since the reference layer has zero grid coordinate. Thus all grid means are fixed. Finally for every \(j\ge1\),
\[
   \Pr\{(x,y)=(e_i,e_j)\}
         =\operatorname{Cov}(x_i,y_j)+p_j\mathbb E x_i .
\]
The remaining mass at \((0,e_j)\) is fixed by \(p_j\). Hence every one of the \(b(l+1)\) thin vertices retains its original positive mass. This proves the covariance lower bound.
\section{Matching moments and character averages}
\begin{lemma}\label{round}
Start from any probability vector \(p\) on \(n\) points with \(p_i\le1/s\), where \(s\ge1\) is an integer. Preserve the linear equations \(Aw=Ap\), including total mass, of rank \(b\). Let \(g_j\) be a finite family of real tests bounded by one in absolute value, with positive prior weights \(\pi_j\) adding to one. For each \(\lambda>0\) there is a feasible \(w\) in the same box, with at most \(2b\) coordinates strictly between the endpoints and
\begin{equation}
       |\langle w-p,g_j\rangle|
         \le \frac{\log(2/\pi_j)}{\lambda}+\frac{\lambda}{s}
                   \quad\text{for all }j. \tag{5}
\end{equation}
In particular its support has at most \(s+2b\) points.

\end{lemma}
\begin{proof} Minimize over this compact polytope
\[
     \Psi(w)=\log\sum_{j,\pm}\frac{\pi_j}{2}
                    \exp(\pm\lambda\langle w-p,g_j\rangle)
                          -\lambda^2\sum_i w_i^2 .
\]
At a minimum let \(I\) index the \(k\) strict coordinates. In those coordinates the Hessian of the log sum is \(\lambda^2\) times the covariance of the restricted signed tests under their normalized exponential weights. It is positive semidefinite with trace at most \(\lambda^2 k\). The feasible direction space supported on \(I\) has dimension at least \(k-b\). On that space the Hessian of \(\Psi\) must be positive semidefinite, since every such direction admits small moves in both signs. But the trace there is at most \(\lambda^2 k-2\lambda^2(k-b)\). Thus \(k\le2b\). Comparison with \(p\) gives \(\Psi(w)\le0\), and \(\sum w_i^2\le1/s\). Isolate each signed term to get (5).

\end{proof}
For rational constraints and rational \(p\), keep all endpoint weights fixed and approximate inside the same face by a rational solution. This preserves the equations exactly by rational elimination and changes all deviations by arbitrarily little. We leave slack in applications. Replacing the coefficient of the negative square by a larger fixed constant gives at most \((1+\delta)b\) strict coordinates at the price of a constant depending on \(\delta>0\).
\begin{lemma}\label{phases}
Let \(\mathcal X\) be the family of \(z:A\to\mathbb C\) of
the form \(z=e(f)\) for a Freiman map into \(\T\). For every
integer \(k\ge0\) it admits a uniform \(2^{-k}\)-net within the
family, with logarithmic size at most \(C K(u+k)\).
\end{lemma}
\begin{proof}
We adapt the two samples in Li's torsion argument
\cite[Section 3]{Li} to the sum rows and all phases.
The first sample uses the following direct matrix estimate.
For \(s\in2A\) let \(L_s\) have real quadratic form
\[
  \langle L_s v,v\rangle=\tfrac12\sum_{x+y=s}(v_x-v_y)^2
\]
on \(\R^A\), summing ordered pairs. Thus \(0\le L_s\le2I\)
and a uniform row has mean \(I/K\) on the orthogonal complement
of the constants. On this complement some list of \(m_0=O(Ku)\)
rows has sum at least \(c m_0 I/K\). To see this, for symmetric
\(H\) and \(0\le L\le 2I\) put \(a(t)=\tr\exp(H-tL)\).
Differentiating the exponential series gives
\[
 -a'(t)=\tr L e^{H-tL},\qquad
 a''(t)=\int_0^1\tr L e^{v(H-tL)}L e^{(1-v)(H-tL)}\,dv
 \le \tr L^2e^{H-tL}\le-2a'(t).
\]
In an eigenbasis of \(H-tL\) the integrand is a sum of
\(|L_{ij}|^2 e^{v\lambda_j+(1-v)\lambda_i}\).
Convexity of the exponential proves the first inequality.
Hence \(-a'(t)\ge e^{-2t}(-a'(0))\), so a fresh uniform
\(L_s\) gives \(\E a(1)\le(1-c_0/K)a(0)\) with
\(c_0=(1-e^{-2})/2\). Iterate with \(H\) the negative sum of
previous rows. For \(m_0=\lceil C Ku\rceil\) the expected trace
is at most \(n e^{-c_0m_0/K}<e^{-c_0m_0/(2K)}\).
One realization therefore has the stated lower bound with
\(c=c_0/2\). We may suppose \(n>1\), the singleton case being
immediate. Counting incident ordered pairs, the selected total
is also at most \(C_1m_0n/K\) with positive probability
simultaneously, by Markov's inequality for this count and for
the trace, increasing \(C,C_1\) if necessary.

For each phase record to fixed small chord cell diameter \(\tau\) the
unit complex numbers \(z_xz_y\) on these rows. There is only
one value per row. Fix a representative \(w\) of one record and
put \(h_x=z_x\overline{w_x}\). Equal records ensure
\(|h_xh_y-1|\le\tau\) for each sampled pair. To handle the
reflection, apply the preceding argument also to the matrices
\(L_s^+\) with the plus sign in place of the minus sign, on all
of \(\R^A\). Their mean is at least \(I/K\), their norm at most
two, and the same trace estimate applies. Both conclusions hold
on the same list by the union bound. Now
\[
 |h_xh_y-1|^2=(\Re h_x-\Re h_y)^2+(\Im h_x+\Im h_y)^2 .
\]
Thus \(n^{-1}\sum_x|h_x-\overline a|^2\ll\tau^2\) for the real
number \(\overline a=n^{-1}\sum_x\Re h_x\).
Since \(|h_x|=1\), we have \(1-\overline a^2\ll\tau^2\).
Separate the two signs of \(\overline a\) in the record and
use \(w\) or \(-w\) as reference accordingly. Taking \(\tau\)
small, each vector differs from its reference by more than
\(1/40\) at fewer than \(n/100\) sites.

Consider a finite \(1/4\)-separated family in a single refined
record. Draw a second independent list of \(\lceil C Ku\rceil\)
uniform sums. For fixed vector and vertex \(x\), each draw has
probability \(1/K\) of meeting \(x\), and then its partner is
uniform in \(A\). Except with probability \(2e^{-c'C u}\),
a strict majority of the incident draws have partners outside
the exceptional set, by the binomial tail bound first for the
number of hits and then conditionally for the partners. A union
bound over \(x\) and averaging gives a fixed list working at
every vertex for at least half the family. Record its sum phases
in arcs of chord diameter \(1/20\). Two successful vectors sharing this
record have at every vertex a common good partner. They differ
therefore by at most \(1/20+2/40<1/4\) at each vertex.
The records separate all successful vectors. Counting both lists
of phase values bounds the packing number by \(\exp(O(Ku))\).

In a ball of chord radius \(1/4\) about a phase, the ratio to
the centre can be written \(e(v_x)\) with \(|v_x|<1/12\).
Each pair comparison of \(v\) is an integer of absolute value
less than one and hence vanishes. Thus \(v\) belongs to the
space of real Freiman functions, of dimension \(O(K)\) by the
degree-one estimate in Section 3 (the equations are rational).
A maximal packing at radius \(2^{-k}/(2\pi)\) in the sup norm
on these vectors has size at most \((1+C2^k)^{O(K)}\), by
comparing volumes of disjoint balls of half that radius.
Exponentiating gives the required local nets. Use a maximal
\(1/4\)-separated family for the centres.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cap}]
\emph{Exact moments with positive weights.}
Put \(s=\min(n,\lceil C Ku/\epsilon^2\rceil)\) for a sufficiently
large absolute constant \(C\). We impose the cap \(1/s\) on all
weights. Use the nets \(\mathcal N_k\) of Lemma~\ref{phases}.
Take the real and imaginary parts of the level-zero functions and, at each \(k\ge1\), the real and imaginary parts of
\[
                 (g-g')/(3\cdot2^{-k})
\]
for all pairs from consecutive nets with \(\|g-g'\|_\infty\le3\cdot2^{-k}\). All these tests are bounded by one. Any phase has a telescoping approximation with these coefficients and terminal uniform error \(2^{-k_{\max}}\). Give each nonempty level total prior proportional to \(2^{-k-1}\), divided equally within it. Then
\[
                 \log(2/\pi_j)\ll K(u+k)
\]
for a test at level \(k\).

Apply (5) with \(p\) uniform and the moment equations of rank \(b=H_2(B)\ll K\log(2K)\) by Section 3. These constraints include the constant. With \(\lambda=\sqrt{sKu}\), summing the errors along the chain gives
\[
       \sup_{g\in\mathcal X}|\langle w-p,g\rangle|
             \ll\sqrt{Ku/s}+2^{1-k_{\max}},
\]
using \(\sum_k 2^{-k}(u+k)=O(u)\). Choose the finite terminal depth and constant in \(s\) to leave room for rational approximation. If \(s=n\), take the uniform law directly. Otherwise \(b\ll Ku\), so the support is \(O(s)\). Include the exact decoder core and the paths of every positive site. This gives the weighted assertion at the claimed carrier size, since the rank \(b\) contributes at most \(2b\) further positive weights. It also works with higher exact moments by using the corresponding rank bound.

\emph{Uniform averaging on an induced set.}
For the uniform assertion recall that \(r\asymp u\) bounds the
depth of the tree in Section 2. Let \(0<\eta=\epsilon/C_0\) for a sufficiently large absolute constant. Choose
\[
    M=\lceil C_1 K r/\eta\rceil,\quad D_0=M/K,\qquad
    l=\lceil C_2 K r(R+\eta^{-2})\rceil,\qquad W=lD_0 .
\]
If \(n\le W\), the full set works as carrier. Otherwise choose \(M\) distinct sums \(\mathcal S\) from \(2A\) so
\[
                  D_0/2\le d_y=|\mathcal S\cap(y+A)|\le2D_0
                       \quad(y\in A).
\]
Here \(M\le Kn\), since \(W=lM/K<n\) and \(l\ge1\). For each \(y\) the random count has hypergeometric mean \(M/K\), as exactly \(n\) sums in \(2A\) belong to \(y+A\). The chance of failure at any \(y\) is at most \(2n e^{-D_0/12}<1\) for the stated large constant. Only a constant factor of accuracy is required.

For independent uniform centres \(x_1,\ldots,x_l\) in \(A\) take the union
\(U=\bigcup_i (A\cap(\mathcal S-x_i))\).
The inclusion probabilities before thinning are
\[
       p_y=1-(1-d_y/n)^l,\qquad p_*=\min_y p_y .
\]
They satisfy \(np_*\ge n(1-e^{-W/(2n)})\ge W/4\) since \(W<n\).
Each centre contributes \(d_{x_i}\le2D_0\) sites, so
\(|U|\le2W\) and \(np_*\le\E|U|\le2W\).
Independently retain each occupied \(y\in U\) with probability \(p_*/p_y\). Call the result \(V\). Then
\[
             \mathbb E\sum_{y\in V}g(y)=p_*\sum_{y\in A}g(y)
\]
for every test. In particular there is no mean degree error to absorb.

For a real test bounded by one, first condition on the centers. The conditional expectation is the sum of \((p_*/p_y)g(y)\) over the union. Changing one center changes that sum by at most \(4D_0\). Bounded differences gives a tail \(2\exp(-c z^2 l)\) at deviation \(zW\). Conditional on the centers, the independent thinning sum has a tail \(2\exp(-c z^2W)\) at the same deviation, since \(|U|\le2W\). Combining the bounds gives failure probability at most \(4\exp(-c' z^2 l)\) at deviation \(2zW\).

Use the nets of the preceding argument and the constant test. On level \(k\) take \(z=C_3\sqrt{K(u+k)/l}\). A union bound over the levels and all tests succeeds with positive probability for \(C_3\) sufficiently large. Telescoping now gives uniform deviation \(O(W\sqrt{Ku/l})\) plus the terminal error \(O(W2^{-k_{\max}})\), since \(|V|\le2W\) and \(np_*\le2W\). Choose \(C_2\) and the depth so the deviation is at most \(\eta W\), including for the constant. Thus \(|V|\gg W\), and the uniform discrepancy on \(V\) is \(O(\eta)\).

Adjoin the weighted carrier constructed above, the center paths, and the paths of both operands of one actual pair for every chosen sum. Their combined size is
\[
          O(Ku^2(R+\epsilon^{-2}))+O(r(l+2M))=O(\eta W).
\]
The ratio \(rl/W=r/D_0\) is \(O(\eta)\) and \(rM/W=rK/l=O(\eta^2)\). The added vertices change uniform discrepancy by \(O(\eta)\). Every retained site of \(V\) is forced by its certified center and pair, so the induced integral group is unchanged. Choose \(C_0\) large enough for the final discrepancy. This proves the uniform theorem. The estimates use only the original doubling constant.
\end{proof}

\section{Uniform transfer to all targets}
Let \(B\) denote the final carrier of Theorem~\ref{cap}. Given any Freiman map on \(B\), denote its unique extension by \(F\). Use either the weighted or uniform approximation, denoted \(\nu\). Write \(p_\lambda(E)\) for the probability that \(F(x)\in E\) under \(x\sim\lambda\), writing \(p_A\) for the original uniform law.
\begin{prop}
For finite nonempty \(P,T\) in the target group and every \(z\),
\[
 p_A(z+P+T-T)\ge p_\nu(z+P)-\epsilon\sqrt{|P+T|/|T|}.
\]
The same estimate holds with the two laws interchanged.
\end{prop}
\begin{proof}
For every character \(\chi\) of the target the composite \(\chi F\) is a Freiman phase, so the two pushforward probability measures differ by at most \(\epsilon\) at every Fourier coefficient. It suffices to work on the finitely generated subgroup containing all sites used in the test. Haar measure on its compact dual is normalized to one, and the transform of a finitely supported function uses a sum.

For any finite nonempty \(P,T\), use the real nonnegative function
\[
             h=|T|^{-1}1_{P+T}*1_{-T}.
\]
It equals one on \(P\), is at most one everywhere, and vanishes off \(P+T-T\). By Cauchy--Schwarz and Plancherel,
\[
                   \int|\widehat h|\le\sqrt{|P+T|/|T|}.
\]
Pair the difference of the two measures with \(h(\cdot-z)\). Fourier inversion gives the two estimates.\end{proof}

Here and below \(P_t=H+\phi(\Lambda\cap tC)\) denotes the image of the dilated parameter body, \(C=-C\) compact convex of dimension \(d\), \(H\) a finite subgroup. It may have arbitrary folds. Take a maximal disjoint packing of half-bodies centred at lattice sites of \(tC\). At most \((2t+1)^d\) such translates fit by volume. Maximality covers those sites by translates of \(C\) at lattice centres, so \(|P_t|\le(2t+1)^d|P_1|\) for \(t\ge1\). Work in the span of the lattice sites if necessary. Taking \(P=T=P_1\) gives the \(5^{d/2}\epsilon\) error and \(P+P-P\subseteq P_3\). Only site counts enter the error. A second choice, \(T=P_t\), gives the loss \(\epsilon\sqrt{|P_{1+t}|/|P_t|}\) on \(P_{1+2t}\).

There is an alternative rank-free transfer at the same body for smoothed scores. For any positive-definite function \(h\) with \(h(0)=1\) and any translation \(z\),
\begin{equation}
 \begin{split}
 \left|\mathbb E_A h(F(x)-z)-\mathbb E_\nu h(F(x)-z)\right|&\le\epsilon,\\
 \left|\mathbb E_{A^2} h(F(x)-F(x'))-
              \mathbb E_{\nu^2}h(F(x)-F(x'))\right|&\le2\epsilon . \end{split}\tag{6}
\end{equation}
Indeed \(h\) is the transform of a probability on the dual, and squared Fourier moduli change by at most twice the coefficient error. For finite targets this is just a nonnegative Fourier expansion. All estimates hold simultaneously, including when the tests or the target are fitted to \(B\).
For a fixed presentation let \(c_\lambda(P)\) be the supremum of \(p_\lambda(z+P)\) over \(z\). A maximal disjoint packing of translates of \(C/6\) centred at lattice sites of \(C\) has at most \(7^d\) members. Consequently \(P_1\) is covered by \(7^d\) translates of \(P_{1/3}\). Apply the proposition to the most populated translate with \(P=T=P_{1/3}\). This yields
\[
 c_A(P_1)\ge 7^{-d}c_\nu(P_1)-5^{d/2}\epsilon
\]
and its reverse. The presentation, including its properness and its doubled parameter count, is unchanged. The optimizing centre can change.

\section{Ellipsoids and polytopes without dilation}
Fix a rank bound \(d\), a lattice site bound \(M\ge1\) and a positive integer \(J\). Consider all tests
\begin{equation}
  x\longmapsto 1\{F(x)\in z+H+\phi(\Lambda\cap C)\}, \tag{7}
\end{equation}
where \(F\) is any Freiman map from \(A\) to any abelian group, \(H\) is any subgroup, \(\phi\) is a homomorphism from a lattice of rank at most \(d\), and \(z\) is any centre. The symmetric convex body \(C\) has at most \(M\) lattice points. The bound here is on parameters. The map may fold. Here symmetry is about zero. Take \(C\) to be any centred ellipsoid or a polytope cut out by at most \(J\) affine inequalities.

\begin{theorem}
For \(0<\epsilon\le1/2\) there is one induced subset \(B\)
with the extension property of Theorem~\ref{extension} such that
\[
 \left|\frac{1}{|B|}\sum_{x\in B}g(x)
       -\frac{1}{n}\sum_{x\in A}g(x)\right|\le\epsilon
 \qquad\text{for every test \(g\) in (7)}.
\]
When \(M\le n^c\) and \(d,J,c,K,\epsilon\) are fixed this takes at most
\[
                       O_{d,J,c,K,\epsilon}(u^3\log(2u+2))
\]
actual vertices.\end{theorem}
\begin{proof} The target, subgroup, map, centre and shape can all be chosen after the induced subset is given. Again any Freiman map on it has its unique extension. The proof uses the short \emph{words} from Section 2, independent of how large the coordinates of the original elements might be.

\smallskip\noindent\emph{Integer coordinates at the occupied scale.}

Work in the span of the lattice sites, of dimension \(a\le d\), with the lattice restricted to that span. In positive dimension choose independent \(v_1,\ldots,v_a\in\Lambda\cap C\) of maximum absolute determinant. In this frame every site of \(C\) has all coordinates in \([-1,1]\) by column replacement. The index \(q\) of the frame lattice is at most \(|\Lambda\cap aC|\), since the half-open fundamental parallelepiped is in \(aC\). In particular
\[
           q\le (2a+1)^a M\le Q,\qquad
                   Q=\lceil(2d+1)^d M\rceil.
\]
This follows by the lattice packing estimate of Section 5. Each coordinate becomes integral after multiplication by \(q\). Thus in the new coordinates the lattice is a subgroup \(\Lambda'\subseteq\mathbb Z^a\), all tested sites are in the integer box \([-Q,Q]^a\), and the transported shape is still an ellipsoid or is given by the same number of inequalities. For dimension zero take the sole parameter zero. No extension of \(\phi\) off \(\Lambda'\) is made.

\smallskip\noindent\emph{Bounding all possible membership patterns.}

Use the row words \(w_x\) of Section 2. For each \(a\) there are at most \(U=n(2Q+1)^d\) candidate pairs \((x,k)\). The purely algebraic part of the test is
\[
     (w_x,1,k)\in L\ \le\ \mathbb Z^{m+1+a}.
\]
In fact take \(L\) to be the kernel on \(\mathbb Z^{m+1}\times\Lambda'\) of the homomorphism sending \((w,b,k)\) to the row evaluation of \(w\) plus \(b(F(o)-z)\) minus the transported parameter evaluation of \(k\), all modulo \(H\). The restriction of \(k\) to the true lattice is built into this subgroup. This avoids any assumption about division in the target.

The intersection of \(L\) with the candidate vectors is specified by the subgroup generated by that intersection. It is determined by at most
\begin{equation}
 t=\left\lceil s+\tfrac12s\log_2(2s)+(m+1)\log_2(2r)
                                      +d\log_2(2Q)\right\rceil,
                      \qquad s=m+1+d, \tag{8}
\end{equation}
selected candidate vectors. Indeed use the basis and index descent of Section 2. For each selected nonzero minor of order \(b\le s\), the absolute determinant is bounded by the product of \emph{column} norms, at most \(b^{b/2}r^{m+1}Q^d\). There are at most \(d\) long columns, however many row readings the decoder uses. Thus there are at most \((U+1)^t\) algebraic acceptance patterns.

On at most \(U\) candidate coordinates the geometric part of one affine inequality has at most \((2U+2)^{a+2}\) patterns. This follows by the hyperplane arrangement bound in coefficient space. The number of open cells of \(N\) hyperplanes in dimension \(p\) is at most \(\sum_{i=0}^p\binom Ni\) by inserting one hyperplane and counting the regions it cuts on that hyperplane. Non-strict inequality on a finite list can be made strict by shifting the constant slightly outward. The same proof for a quadratic inequality uses the monomials of degree at most two and at most \((a+2)^2\) parameters. Intersect the geometric and algebraic acceptance patterns and project existentially to \(x\). This last operation cannot increase their count. Hence the logarithm of the number of traces on \(A\) is at most
\begin{equation}
          L_*=\log(2d+2)+
          \big[t+(d+2)^2+J(d+2)\big]\log(2U+2). \tag{9}
\end{equation}
The bound does not count ambient groups, subgroup orders, determinants of the original charts or denominators of their characters.

Repeat the thinning argument in Section 4 with the same number of sampled sums and increase the number of centres by \(\lceil C(1+L_*)/\eta^2\rceil\). Here the site bound \(M\) in this section is independent of the number of sampled sums. Include all the indicators just counted in the bounded differences argument, using \(z=\eta\) and a union bound. The path overhead relative to the expected union size does not increase. In the fixed-parameter regime \(m=O(u)\), \(\log Q=O(u)\), \(t=O(u\log(2+u))\), so \(L_*=O(u^2\log(2+u))\). Multiplying the number of centres by the degree bound \(O(u)\) gives the claimed size.
\end{proof}
In particular the optima for the original uniform law and the uniform carrier differ by at most \(\epsilon\) when the same restrictions on rank, facets and doubled count are imposed. Indeed they optimize over the same maps by extension, and the same individual window has error at most \(\epsilon\). One may take \(M=n\) for the original doubled budget.
\section{The cost of independent observed differences}
Write \(U_k(A)\) for the group presented as in Section 2, using equalities of \(k\)-term sums, \(k\ge2\). Every observed difference \(d=x-y\) has a well-defined lift \([x]-[y]\) by padding pair relations. We use \(\mathbb N\) to include zero.

\begin{prop}
Suppose the lifts of \(d_1,\ldots,d_r\in A-A\) are independent over \(\Q\) in \(U_k(A)\otimes\Q\). Then
\[
 \sum_{j=1}^r\frac{|A\cap(A+d_j)|}{|A|}
      \le\log_k\frac{|kA|}{|A|}.
\]
For \(k=2\) the right-hand side is \(\log_2 K\), and the coefficient one is sharp.
\end{prop}
\begin{proof}
The universal copy of \(A\) has the same \(k\)-sum table, since its relations hold and evaluation back to the original group reflects equality. The case \(r=0\) is immediate. Assume \(r\ge1\). The independent differences generate a free subgroup \(H\simeq\Z^r\). Split the universal copy into its occupied cosets modulo \(H\), translating each fibre to a set \(P_i\subset\Z^r\) of size \(n_i\) in the basis of these differences.

Compress each coordinate line to its nonnegative initial interval, cycling until all fibres are downsets \(L_i\). For any fixed tuple of \(k\) fibres this cannot increase the sumset size. At a fixed complementary sum the new interval sums are nested and the longest has length \(1+\sum_j(a_j-1)\) for some tuple of nonempty lines of lengths \(a_j\). The original lines have at least this many sums. Each compression can only increase the nearest-neighbour overlaps, since it minimizes the boundary on each line and makes the overlap of parallel lines the smaller cardinality. After the first pass all coordinates are nonnegative, so strict changes decrease an integer sum of coordinates.

For a downset \(L\) define \(E_k(L)=\bigcup_{x\in L}\prod_j[0,kx_j+1]\). Partition each axis into \([0,1]\) followed by the intervals \([k(a-1)+1,ka+1]\) for \(a\ge1\). Up to null boundaries this gives
\[
 V_i=\vol E_k(L_i)=\sum_{x\in L_i} k^{|\supp x|}.
\]
For \(k\) chosen indices, repetitions allowed, the Minkowski average of their \(E_k\)'s is contained in \(E_1(L_{i_1}+\cdots+L_{i_k})\), by the defining boxes. The latter has volume equal to the sumset size. Brunn--Minkowski thus gives a lower bound \((\sum_j V_{i_j}^{1/r}/k)^r\) on the original mixed sum count. Fix \(k-1\) indices equal to a maximizer of \(V_i\) and vary the remaining one. These sums lie in distinct quotient cosets and each has at least \(V_i\) elements. Consequently \(|kA|\ge\sum_i V_i\). In a downset the sum of support sizes equals the total number of positive coordinate steps with both endpoints present. Jensen's inequality over the \(n\) sites and the overlap comparison prove the bound. On \([0,L)^r\cap\Z^r\) the two sides tend to \(r\) as \(L\to\infty\).
\end{proof}

\section{A finite test for a fixed covering budget}
The universal integral group also gives a finite test for the existence of a possibly noninjective cover. Write \(U=\Z^{n-1}/L\) for the anchored presentation. Use at most \(M\) translates of one symmetric convex coset progression, of rank at most \(r\) and parameter count at most \(V\). Here \(M,V\ge1\) and \(r\ge0\) are integers. The count is the number of lattice sites times the period order, irrespective of collisions.
\begin{theorem}
Put \(r_0=\max(1,r)\) and define
\[
 \begin{aligned}
 \Delta_0&=(2r_0)^rV,& W&=1+r_0!\Delta_0^{r_0},\\
 t&=\max(1,(n-1)(n+\lfloor\log_2 V\rfloor)),&
 b&=\max(4,V,W),\\
 B&=t!\,b^t,& J&=\operatorname{lcm}(1,2,\ldots,B+1).
 \end{aligned}
\]
The labelled image in \(U/JU\) has exactly the original two-sum table. It admits the prescribed cover if and only if the universal copy in \(U\) does. In that case every realization of the table admits such a cover.
\end{theorem}
\begin{proof}
The universal copy maps to every anchored realization. The subgroup order can decrease under the image, so feasibility descends. We prove the converse from the finite quotient.

Restrict a given parameter lattice to the subgroup generated by its sites and use an integral basis there. This does not change the sites, since the subgroup is contained in the original lattice. If its rank is \(s>0\), select \(s\) sites of maximal absolute determinant \(\Delta\). Their half-open fundamental parallelotope lies in \(sC\), where \(C\) is the restricted parameter body. It contains \(\Delta\) lattice sites. Within each residue class modulo \(2s\), subtracting a fixed member and dividing by \(2s\) injects the sites of \(sC\) into those of \(C\). Hence \(\Delta\le(2s)^s V\le\Delta_0\). In the selected frame every site has coordinates at most one in modulus. After scaling by \(\Delta\), the new lattice lies in \(\Z^s\) and contains \(\Delta\Z^s\). A triangular Hermite basis has entries bounded by \(\Delta\) since the pivots divide \(\Delta\). Cramer's rule gives site coordinates of modulus at most \(s!\Delta^s<W\) in that basis. At rank zero there is just the zero parameter.

Retain the finite parameter set, a decomposition of the period into cyclic groups of orders \(d_j\ge2\) with \(\prod d_j\le V\), and a membership witness for each labelled point. With \(l\) cyclic factors these give \(n+l\) equations in the group,
\[
 d_j h_j=0,\qquad x_a=t_{\iota(a)}+\sum_{\nu=1}^s q_{a,\nu}g_\nu+
                    \sum_{j=1}^l c_{a,j}h_j,\qquad 0\le c_{a,j}<d_j.
\]
Represent group variables in \(\Z^{n-1}\), inserting additional unknown coefficients of the generators of \(L\) for each equation. This gives an integer system \(Dy=v\), solvable modulo \(J\), with at most \(t\) rows and entries of \([D\mid v]\) bounded by \(b\).

All minors of the augmented matrix have modulus at most \(B<J\). If \(v\) is outside the rational column span of \(D\) of rank \(k\), a nonzero augmented minor of order \(k+1\) would be divisible by \(J\), impossible. Otherwise the class of \(v\) is torsion in \(\operatorname{coker}D\). By Smith form the torsion order divides a nonzero \(k\)-minor, hence divides \(J\). But the class also lies in \(J\operatorname{coker}D\), whose intersection with torsion is zero. This includes rank zero with the empty minor convention. Lifting the equations gives the desired cover, possibly with smaller period. The same integer argument applied to membership of any difference of pair sums in \(L\) proves preservation of the table, since those right sides have entries of modulus at most two.
\end{proof}

In particular the quotient has order at most \(J^{n-1}\). This is an exact finite decision procedure. For each rank up to \(r\) enumerate symmetric site sets in the bounded integer box and retain those equal to the lattice sites of their convex hull. The finite target permits exhaustive enumeration of all evaluations and translates. The argument does not assert preservation of properness under arbitrary homomorphic images.

\end{document}